\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\allowdisplaybreaks
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{1 January 2027}
\title[Local recovery from Stieltjes and Poisson data]{Local spectral recovery from noisy Stieltjes transforms \\ and their imaginary parts}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Local spectral recovery from noisy Stieltjes transforms and their imaginary parts},
 pdfkeywords={Stieltjes inversion, Poisson integral, Lorentzian broadening, Cauchy deconvolution, analytic continuation, minimax recovery, adaptive sampling},urlcolor=blue}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
On a fixed segment we compare recovery of local Lipschitz spectral statistics from a noisy Stieltjes transform and from its imaginary part alone. With total mass at most one and uniform error $\epsilon$, complex observations give optimal error of order $1/\log(1/\epsilon)$, whereas observing the Poisson integral alone gives order $1/(\log\log(1/\epsilon))^2$. We prove matching bounds with finitely many adaptive samples and determine the transition under weighted mass bounds, including a regime with no uniform consistency from imaginary data. We also recover local pair statistics from complex data and apply the estimates to zeros of completed automorphic $L$-functions.
\end{abstract}
\maketitle

\section{The finite observation problem}
Theorem~\ref{imaginary} shows that discarding the real part of a complex resolvent changes even the number of logarithms in the optimal recovery rate. How many resolvent evaluations suffice to estimate every Lipschitz statistic on a given spectral window? Theorem~\ref{discrete} separates the cost of sampling from the cost of measurement error. A fixed design with order $\log(M/\epsilon)$ points achieves the same order of accuracy as continuous observation. Formula~\eqref{rule} gives the reconstruction.

Grabovsky \cite{Grab} reconstructs Stieltjes functions from approximate values and describes uncertainty at other frequencies. Our target is the underlying measure tested against a whole local function class. We control the error caused by omitting the two unobserved tails of the contour, and give separate lower bounds for noise and for a limited number of samples.

Fix $\eta=1/16$ and let $\mu$ be a positive measure on $\R$ with
\[
 \int_\R (1+u^2)^{-1}\,d\mu(u)\le M .
\]
For a real constant $c$ let
\begin{equation}\label{obs}
 H(z)=c+\int_\R \left(\frac1{z-u}+\frac{u}{u^2+\eta^2}\right)d\mu(u),\qquad
 |Y(x)-H(x-i\eta)|\le\epsilon\quad (|x|\le2).
\end{equation}
Here $Y$ is measurable. The integral is absolutely convergent and the constant allows any real normalization. Let $\mathcal F$ be the real functions supported in $[-1,1]$ with Lipschitz constant at most one. In particular $\|f\|_\infty\le1$.

\begin{thm}\label{main}
For every integer $m\ge2$ there is a linear rule in $f$ and real-linear rule in $Y$, denoted $\mathcal L_m(f;Y)$, with
\[
 \sup_{f\in\mathcal F}\left|\mathcal L_m(f;Y)-\int f\,d\mu\right|
 \le C\big(M/m+\epsilon e^{3m/8}\big).
\]
For $0<\epsilon\le M/10$, the minimax error over \eqref{obs}, even allowing nonlinear recovery, is comparable with absolute constants to
\[
 \boxed{\qquad M/\log(M/\epsilon).\qquad}
\]
This rate also holds for the supremum error on local Lipschitz pair statistics, with $M$ replaced in the numerator by $M^2$.
\end{thm}

Noise in inverse Cauchy transforms is closely related to supersmooth deconvolution. Dedecker and Michel \cite{DM} obtain logarithmic Wasserstein rates in a statistical model with independent samples. Here we observe a deterministic complex transform over a finite aperture. Neither finite total mass nor observations outside the aperture are required. In the arithmetic setting, the relation between pair statistics and logarithmic derivatives has been studied through global mean squares \cite{GGM}. The present estimate recovers arbitrary local Lipschitz tests directly, with no averaging hypothesis on the spectrum.

\subsection{The cost of observing only the imaginary part}
Often only the Lorentzian broadening of a spectrum is recorded. With
\[
 P_y(x)=\frac{y}{\pi(x^2+y^2)},\qquad
 g(x)=\pi^{-1}\operatorname{Im}H(x-i\eta)=(P_\eta*\mu)(x),
\]
this means observing $g$ on $[-2,2]$. Even for finite measures this change has a large effect on resolution. For $0\le p\le1$ impose
\[
 \int (1+u^2)^{-p}\,d\mu(u)\le M.
\]
At $p=0$ this is a total mass bound. At $p=1$ it is the original assumption.

\begin{thm}\label{imaginary}
Let $N\ge1$, $0<\epsilon\le M/10$. From $N$ deterministic adaptive samples of $g$ with errors at most $\epsilon$, the minimax simultaneous error $E_{N,p}$ over $\mathcal F$ satisfies
\[
 \boxed{\quad
 E_{N,p}\asymp_p\ \frac{M}{[1+\log(1+\min\{N,\log(M/\epsilon)\})]^{2(1-p)}} .
 \quad}
\]
The same formula holds for continuous observations with $N=\infty$. Fixed sites achieve this order. In particular finite mass gives an inverse squared double logarithm in the noise level. With just the original weighted bound there is no uniform convergence as the noise tends to zero.
\end{thm}

Trefethen \cite{T} quantifies the exponential loss of precision for analytic continuation along a strip. Inverting the imaginary part requires such continuation to recover a nonlocal correction. The exponent $2(1-p)$ measures the size of the correction hidden beyond the accessible interval. To obtain a matching lower bound we construct a family of analytic data that vanish at all the sampled points and whose inverse transforms admit a common positive majorant.

\begin{lem}\label{stripprop}
Let $\nu$ be a signed difference of two admissible measures with $M=1$, and write $h=P_\eta*\nu$. For $K=\min(N,\log(1/\epsilon))$ sufficiently large one can choose at most $N$ fixed sites in $[-2,2]$ so that $|h|\le2\epsilon$ there implies
\[
 \sup_{|x|\le L}|h(x)|\le C e^{-c\sqrt K},\qquad
 \sup_{|x|\le1}|h(x+i(\eta-\delta))|
       \le C\delta^{-2}e^{-c\delta\sqrt K},
 \quad L=c_0\log K,\quad \delta=L^{-4},
\]
for absolute positive constants.
\end{lem}
\begin{proof}
The complex extension to $|\operatorname{Im} z|<\eta$ by the same integral satisfies
\[
 |h(z)|\le C(1+|\operatorname{Re}z|^2)(\eta-|\operatorname{Im}z|)^{-2},
\]
by factoring the denominator and separating $|u|>2|z|+2$. Write $r=\eta/32$. Take $k=\lfloor c_1 K\rfloor$ Chebyshev roots on $[-r,r]$. On $|z|\le r$ the cardinal polynomials are bounded by $4^k$ from their product formulas and $|T_k'|\ge k$ at each standard root. The error of interpolation of $h$ on this disk is at most $C(2/7)^k$ by the contour remainder on $|z|=8r$, bounding each numerator factor by $2r$ and each denominator factor by $7r$. Thus $|h|\le C e^{-cK}$ there if $c_1$ is small enough.

Take disks centered along the real axis, with steps at most $r$. On every disk of radius $4r$ over $[-L,L]$ the bound is $B=C(1+L^2)$. Three circles at radii $r,2r,4r$ at each step take the bound relative to $B$ to its square root, controlling the next disk of radius $r$. At most $1+L/r$ steps in either direction suffice. For small $c_0$ this gives $C e^{-c\sqrt K}$ throughout the disks of radius $r$. At $|x|\le1$ apply three circles once more with radii $r,\eta-\delta,\eta-\delta/2$. The weight on the inner logarithm is at least $c\delta$, giving the second estimate.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{imaginary}]
Scale by $M$ to take $M=1$. For bounded $K$ use the zero estimator. For larger $K$ take any positive measure consistent with the data and the mass bound and estimate all tests using that measure. For its difference $\nu$ from the true measure use Lemma~\ref{stripprop}. Partial fractions give
\[
 2\operatorname{Re}h(x+i(\eta-\delta))=
 (P_\delta*\nu)(x)+(P_{2\eta-\delta}*\nu)(x).
\]
In the second term changing $2\eta-\delta$ to $2\eta$ costs at most $C\delta$ locally by differentiation. The result is $P_\eta*h$ by the Poisson semigroup property. Against a test $f\in\mathcal F$, replacing $P_\delta*\nu$ by $\nu$ costs $O(\delta\log(1/\delta))$. Indeed integrate $\min(|y|,2)$ against $P_\delta(y)$ for $|u|\le2$, and use $|(P_\delta*f)(u)|\le C\delta/(1+u^2)$ outside.

It remains to bound $P_\eta*h$ for $|x|\le1$. The part $|y|\le L$ is bounded by the first estimate in the lemma. For the tail use
\[
 \int_{|y|>L}\frac{|h(y)|}{1+y^2}\,dy
 \le C L^{-2(1-p)}\int(1+y^2)^{-p}|h(y)|\,dy
 \le C_p L^{-2(1-p)}.
\]
For the last inequality, convolution of $(1+y^2)^{-p}$ with $P_\eta$ is bounded by a constant times the same weight. This holds at $p=0,1$ by normalization and the semigroup property, and between them by Jensen's inequality. These estimates prove the upper bound.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{imaginary}]
Again scale to $M=1$. Put $R=A+\log(1+K)$ for a sufficiently large absolute $A$. We construct two positive densities giving the same observations. For any list of sites $x_1,\ldots,x_N$ in $[-2,2]$ put
\[
 b(z)=e^{-\cosh(z-R)} B(z),\qquad
 B(z)=
 \begin{cases}
 \prod_{j=1}^N\tanh^2(z-x_j),& N\le\log(1/\epsilon),\\
 1,& N>\log(1/\epsilon).
 \end{cases}
\]
In the second case there is no need to specify any sites. On $|\operatorname{Im}z|\le\eta$ we have $|B|\le1$, since $|\tanh z|\le1$ on $|\operatorname{Im}z|\le\pi/4$. On $[R,R+1]$ one has $B\ge1/2$ since the sum of the deficits $1-\tanh^2(x-x_j)$ is at most $4Ne^{-2(R-2)}$ in the product case.

The real integrable density
\[
 d(x)=b(x+i\eta)+b(x-i\eta)-(P_\eta*b)(x)
\]
satisfies $P_\eta*d=b$. Indeed shifting the Fourier contours multiplies $\widehat b$ by the factors $e^{\pm\eta\xi}$ for the convention $e^{-ix\xi}$. The multiplier of $P_\eta$ is $e^{-\eta|\xi|}$. The shift is justified by double exponential decay. On $[-1,1]$ the shifted terms are negligible while the positive convolution receives at least $c/R^2$ from $[R,R+1]$. Thus $d(x)\le-c/R^2$ there. Moreover $|d(x)|\le W(x)=C/(1+(x-R)^2)$ uniformly in the list, by the same decay and the Poisson semigroup property.

Take $\alpha=c_p R^{2p}$ small enough in its constant that $\alpha(W\pm d)$ obey the weighted mass bound. This follows from the weight estimate in the upper proof. Run the sampling rule first on $\alpha W$ with zero errors. For the resulting sites both perturbed densities admit this transcript. Indeed in the first case $b$ vanishes there, and in the second case
$\alpha\|b\|_{\infty,[-2,2]}\le\alpha\exp(-e^{R-2}/2)\le\epsilon$.
The argument includes adaptive sites because the majorant is independent of the list. Integrating against $(1-|x|)_+$ separates the two targets by at least $c_p R^{-2(1-p)}$.
\end{proof}

\begin{cor}\label{finitephase}
The complex-data rate of Theorem~\ref{main} remains sharp under every one of the stronger weighted bounds above, even for positive measures supported in $[-1/2,1/2]$. On the full class with weight exponent $p$, the ratio of the continuous imaginary-data minimax error to its complex counterpart has order
\[
 \frac{\log(M/\epsilon)}
 {[1+\log(1+\log(M/\epsilon))]^{2(1-p)}}.
\]
\end{cor}
\begin{proof}
Only a lower bound for complex observations is needed. Push $M(1\pm\cos n\theta)\,d\theta/\pi$ from $[0,\pi]$ to the line by $u=\cos(\theta)/2$, for an integer $n\ge2$. Each has mass $M$. Their difference integrates all polynomials of degree below $n$ to zero. For $|x|\le 2$ the regularized kernel in \eqref{obs} is analytic and uniformly bounded as a function of $u$ on a fixed Bernstein ellipse about $[-1/2,1/2]$ whose imaginary semiaxis is below $\eta/2$. The Chebyshev series tail after degree $n-1$ is at most $C\rho^{-n}$ for some $\rho>1$, by the Laurent coefficient bound under $u=(z+z^{-1})/4$. Thus for $n$ of order $\log(M/\epsilon)$, with a sufficiently large constant, both measurements with $c=0$ admit their midpoint as data.

The difference of the two cumulative masses at $\cos(\theta)/2$ has modulus $2M|\sin n\theta|/(\pi n)$. Integrating over the support gives at least $cM/n$ by restriction to $[\pi/4,3\pi/4]$. A test with derivative equal to the sign of this cumulative difference on the support realizes this absolute integral by parts. Center its endpoint values symmetrically, so both have modulus at most $1/2$, and taper it linearly to zero at $\pm1$. The resulting test lies in $\mathcal F$.
\end{proof}

\section{An entire approximation with a small exterior tail}
Write $S(z)=\sin(z)/z$, with $S(0)=1$, and set
\[
 K_m(z)=b_m S(mz)^4 S(z)^{2m},\qquad
 b_m^{-1}=\int_\R S(mx)^4 S(x)^{2m}dx,\qquad
 W_f(z)=\int_{-1}^1 f(u)K_m(z-u)\,du .
\]
The fourth power resolves scale $1/m$. The second suppresses exterior tails.

\begin{lem}\label{kernel}
There are absolute constants $C,c_0>0$ such that
\begin{align*}
 |W_f(x)-f(x)|&\le C/(m(1+x^2)),\\
 \int_{-2}^2 |W_f(x-i\eta)|\,dx&\le C e^{3m/8},\\
 \int_{|x|>2}(1+x^2)|W_f(x-i\eta)|\,dx&\le C e^{-c_0m}.
\end{align*}
\end{lem}
\begin{proof}
On $|x|\le1/(2m)$, both factors of the real kernel are bounded below by absolute positive constants after exponentiation, by $S(x)\ge1-x^2/6$. Thus $b_m\le Cm$. Also $\int |x|K_m(x)\,dx\le C/m$ by the fourth power and scaling. This proves the first estimate for $|x|\le2$. Outside, $|x-u|\ge|x|/2$ gives $|W_f(x)|\le C m^{-3}|x|^{-4}$.

For the second estimate, $|S(z)|\le e^{|\operatorname{Im}z|}\min(1,|z|^{-1})$ by the cosine integral and the sine formula. Integrating $m\min(1,|mx|^{-4})$ costs a constant. The total exponential is $e^{6m\eta}$.

If $|v|\ge1$, then $|S(v-i\eta)|^2=(\sin^2 v+\sinh^2\eta)/(v^2+\eta^2)\le 3/4$. Indeed $|\sin v/v|\le\sin 1$ by monotonicity to $\pi$ and the trivial bound thereafter. Thus for $|x|>2$,
\[
 |W_f(x-i\eta)|\le C m^{-3}|x|^{-4}
       \big(e^{1/4}\cdot 3/4\big)^m .
\]
The base is strictly less than one. This gives the final estimate.
\end{proof}

\section{The reconstruction rule}
Center the observed function by setting $Y_0(x)=Y(x)-\operatorname{Re}Y(0)$ and similarly $H_0=H-c$. Use
\begin{equation}\label{rule}
 \mathcal L_m(f;Y)=\frac1\pi\operatorname{Im}\int_{-2}^2 W_f(x-i\eta)Y_0(x)\,dx.
\end{equation}
The two factors in the integral are multiplied without conjugation.

\begin{lem}\label{contour}
One has
\[
 \int W_f\,d\mu=\frac1\pi\operatorname{Im}\int_\R W_f(x-i\eta)H_0(x-i\eta)\,dx.
\]
\end{lem}
\begin{proof}
For a single atom at $u$, integrate the product of $W_f$ with the corresponding kernel in \eqref{obs} on the boundary of the strip between the two horizontal lines. The vertical sides of truncated rectangles vanish in the limit by fourth-power decay, and conjugation relates the horizontal integrals. The residue is $W_f(u)$. To integrate this identity, note that uniformly in $x,u\in\R$
\[
 \left|\frac1{x-i\eta-u}+\frac{u}{u^2+\eta^2}\right|
 \le C\frac{1+x^2}{1+u^2}.
\]
Indeed at $x=0$ the expression inside the modulus is $i\eta/(u^2+\eta^2)$. For the difference use
$|x|/(|x-i\eta-u|\,|i\eta+u|)$ and $|i\eta+u|\le|x-i\eta-u|+|x|$.
Lemma~\ref{kernel} justifies Fubini.
\end{proof}

The first estimate of Lemma~\ref{kernel} costs $CM/m$ upon integration against $\mu$. In Lemma~\ref{contour} the omitted tails cost $CM e^{-c_0m}$ by the last two estimates above. Finally $|Y_0-H_0|\le2\epsilon$ on the observed line segment, so the middle bound of Lemma~\ref{kernel} proves the upper estimate of Theorem~\ref{main}. Take $m=\max(2,\lfloor\log(M/\epsilon)\rfloor)$ for the rate.

\section{Indistinguishable lattices}
For an integer $n\ge2$ consider
\[
 \mu_\theta=\frac{M}{6n}\sum_{j\in\Z}\delta_{(j+\theta)/n},
 \qquad \theta=0,\tfrac12 .
\]
Comparison with the integral on each half-axis bounds the weighted mass by $M(\pi+2/n)/6$. Taking $c=0$, the symmetric partial fraction expansion of the cotangent gives
\[
 H_\theta(z)=\frac{\pi M}{6}\cot(\pi(nz-\theta)).
\]
The regularizing terms cancel by symmetry, pairing points across zero. On the lower observation line the difference between the two transforms has modulus at most
\[
 \frac{2\pi M}{3}\frac{e^{-2\pi n\eta}}{1-e^{-2\pi n\eta}} .
\]
Take $n=\lceil \log(10M/\epsilon)/(2\pi\eta)\rceil$. The midpoint of the two transforms is admissible data for both. Yet
\[
 f_n(x)=\min\big(\operatorname{dist}(x,n^{-1}\Z),(1-|x|)_+\big)
\]
belongs to $\mathcal F$, vanishes on the first lattice and equals $1/(2n)$ at the shifted lattice points in $[-1/2,1/2]$. The integrals differ by at least $M/(12n)$. This proves the minimax lower bound. The two lattices are the zeros of $\sin(\pi nz)$ and $\cos(\pi nz)$ with a common normalization of their counting measures.

\section{The exact order of the sample budget}
The continuous observation idealization can be removed. Let $\mathcal E_N$ be the worst-case minimax error of the single-test problem, where a deterministic algorithm receives at most $N$ complex measurements with error at most $\epsilon$ and must return a linear functional on tests or any other simultaneous system of estimates. Sample locations in $[-2,2]$ may depend on earlier measurements. The error is the supremum over $\mathcal F$ after sampling.
\begin{thm}\label{discrete}
For every $N\ge1$ and $0<\epsilon\le M/10$,
\[
 \mathcal E_N\asymp M\left(\frac1N+\frac1{\log(M/\epsilon)}\right)
\]
with absolute constants. A fixed set of sites suffices for the upper bound.
\end{thm}
\begin{proof}
Include $0$ among the sites. Divide the interval into a fixed number $J$ of equal subintervals of length at most $\eta/4$. On each use the $k$ roots of the Chebyshev polynomial of degree $k$, affinely scaled. Interpolate the observations after subtraction of the real part at zero. The true centered transform as a function of $x$ extends analytically to the disk of radius $\eta/2$ around each midpoint and is bounded there by $CM$, by the same subtraction estimate as in Lemma~\ref{contour}. The degree $k-1$ Taylor remainder is therefore at most $CM4^{-k}$ on the subinterval.

The interpolation norm is at most $k^2$. Indeed the cardinal polynomial at a Chebyshev root $r$ in the standard interval is $T_k(x)/((x-r)T_k'(r))$, bounded by $k$ since $\|T_k'\|_\infty\le k^2$ and $|T_k'(r)|\ge k$. The first inequality follows from $|\sin(k\theta)|\le k|\sin\theta|$. Hence this piecewise approximation has uniform error at most $Ck^2(M4^{-k}+\epsilon)$. Use it in place of $Y_0$ in \eqref{rule} with $m=k$. Taking
\[
 k=\min\left(\left\lfloor\frac{N-1}J\right\rfloor,
                  \lfloor\log(M/\epsilon)\rfloor\right)
\]
gives error $O(M/k)$, since $\epsilon/M\le e^{-k}$. When $k<2$ the zero estimator suffices with an absolute constant.

For the sample lower bound take $L=4N$ equally spaced sites $u_i$ in $[-1/2,1/2]$ including the endpoints. Run the algorithm on exact data from mass $M/(2L)$ at each site with $c=0$. The resulting sample map on the real mass vector has rank at most $2N$. Its kernel intersects $[-1,1]^L$ in a polytope of dimension at least $L-2N$. At any vertex $v$ at least $L-2N$ coordinates have modulus one, since otherwise a free kernel direction would remain. The two mass vectors $M(1\pm v_i)/(2L)$ are admissible and yield the same observations, inductively also for adaptive locations. Specify a test by $f(u_i)=\operatorname{sgn}(v_i)/(2L)$, interpolate linearly and taper to zero at $\pm1$. This belongs to $\mathcal F$ and separates the two integrals by at least $M/(4L)$. Combining with the lattice lower bound proves the theorem.
\end{proof}

\section{Pair statistics}
For a function $f$ supported in $[-1,1]^2$ with Lipschitz constant at most one in each variable separately, consider
\[
 I_f=\iint f(u,v)\,d\mu(u)d\mu(v).
\]
These tests include tapered functions of the difference $u-v$, after division by a known Lipschitz bound. The real signed density
\[
 g(u)=\frac1\pi\operatorname{Im}\int_{-2}^2 K_m(x-i\eta-u)Y_0(x)\,dx,\qquad |u|\le1,
\]
represents \eqref{rule}. Replace each factor $d\mu$ in $I_f$ by $g(u)du$ on $[-1,1]$.

\begin{prop}
With $m$ chosen as for the one-variable rate, the resulting error is at most $C M^2/\log(M/\epsilon)$, and this order is optimal.
\end{prop}
\begin{proof}
We first show $\int_{-1}^1 |g|\le CM$. For $\|f\|_\infty\le1$ supported on $[-1,1]$, even without a Lipschitz bound, $|W_f(x)|\le C/(1+x^2)$ by the real kernel estimate and positivity. The shifted estimates and the contour identity still hold. Thus $|\int f g|\le C(M+\epsilon e^{3m/8})$, as desired by taking the sign of $g$. Now replace the two factors successively. Each replacement costs at most the single-variable error times the total variation of the unchanged factor on $[-1,1]$, at most $CM$. For the lower bound use $f_n(u)(1-|v|)_+$ on the two lattices. Its integral vanishes on the first and is at least $M^2/(144n)$ on the second.
\end{proof}

For counting measures of simple spectra one removes the diagonal by subtracting $\int f(u,u)\,d\mu(u)$, a single test with Lipschitz constant at most two. For multiplicities this subtraction removes only identical indices, retaining distinct indices at equal positions. A known normalization of the counting measure scales the diagonal term accordingly.

\section{Critical zeros from a finite vertical segment}
Let $F(z)$ be a constant phase times $\Lambda_\pi(1/2+iz)$ for a unitary cuspidal representation over a number field. In the norm twist case $|\cdot|^{i\beta}$ clear the poles by the factor $(z+\beta)^2+1/4$. By OpenAI \cite[Theorem 1.1 and \S4]{O} the phase can be chosen to make $F$ real on the axis, the order is at most one, and every zero $\gamma$ is real. For any center $t$ and scale $R>0$, put
\[
 H(z)=R(F'/F)(t+Rz),\qquad
 \mu=\sum_\gamma \delta_{(\gamma-t)/R}.
\]
Hadamard factorization gives \eqref{obs} with a real constant, because changing the regularization changes only the real constant and the quadratic tails are summable. The mass budget is itself observable,
\[
 \int\frac{d\mu(u)}{1+u^2}\le \eta^{-1}\operatorname{Im}H(-i\eta)
 \le \eta^{-1}(\operatorname{Im}Y(0)+\epsilon).
\]
Thus a segment of length $4R$ at real part $1/2+R/16$ suffices to estimate the local statistics. For a normalized statistic one scales both $H$ and the error bound by the same factor. The lower bounds concern the full measure class and already occur for real entire functions of exponential type.

\section*{How much phase information is needed?}
Let $M=1$, $0\le p\le1$, and $K=\log(1/\epsilon)$.
In addition to observing $P_\eta*\mu$ throughout $[-2,2]$, allow
$q$ deterministic adaptive samples of $\operatorname{Re}H(x-i\eta)$
on the same interval. Both channels have uniform error at most
$\epsilon$, and $c$ in \eqref{obs} is unknown. Denote the minimax
simultaneous error on $\mathcal F$ by $D_{q,p}(\epsilon)$.

In Lemma~\ref{stripprop} the accessible interval has length of order
$\log K$. Sources beyond this interval suggest a real part with
successive Taylor coefficients smaller by powers of $\log K$.
This suggests a transition far below the sample count for recovering
the complex transform from scratch in Theorem~\ref{discrete}.

\begin{slateconjecture}
For every fixed $p$ and every fixed $a\ge0$, if
$q=\lfloor a\log K/\log\log K\rfloor$, then
\[
 \lim_{\epsilon\downarrow0}
 \frac{\log(1/D_{q,p}(\epsilon))}{\log K}=\min\{a,1\}.
\]
\end{slateconjecture}

\begin{slatequestion}
For $p=0$ replace the real samples by continuous observations of
$P_{b\eta}*\mu$ on the same interval, with the same error and fixed
$b>1$. What is the sharp rate as a function of $b$? The case $b=2$
is singled out by the correction $P_{2\eta}*\nu$ in the proof of
Theorem~\ref{imaginary}. Can two broadening widths always recover
the complex-data rate?
\end{slatequestion}

\begin{slatequestion}
For $p=1$ retain the continuous first channel but allow a real
sample of precision $2^{-j}$ at cost $j\in\N$, $j\ge1$.
What is the least worst-case total cost, with adaptive choice of
both sites and precisions, for error at most $C/K$ for a fixed
sufficiently large $C$? In particular, is the order
$(\log K)^2/\log\log K$ unavoidable?
\end{slatequestion}

\end{document}